\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Spin waves and replica twists on cubic tori without reflection positivity},
pdfauthor={Yan Ru Pei},
pdfkeywords={infrared bound, O(n) model, spin waves, replica twists, fourth moments}}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Spin waves and replica twists on cubic tori\\ without reflection positivity}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25768733}{\nolinkurl{https://doi.org/10.5281/zenodo.25768733}}}
\date{December 29, 2026\releaseDOI}
\begin{document}
\maketitle

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\Lap}{\mathcal L}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cM}{\mathcal M}

\begin{abstract}
For the classical \(O(n)\) ferromagnet with \(n\ge 3\) on a three-dimensional cubic torus of side \(L\), we prove a two-sided spin-wave estimate without reflection positivity. The weights are translation invariant and nonnegative, with nearest-neighbor weights at least \(a>0\) and bounded total weight at each site. At inverse temperature \(\beta\), the structure factor multiplied by \(\beta\) and the weighted Laplacian eigenvalue tends to \(n-1\) uniformly over all nonzero modes, sizes and such weights as \(\beta a/L\) tends to infinity. The estimate also holds for \(n=2\). We condition on one spin plane at a time and control the conditional mean of the longitudinal fluctuation. For \(n\ge 3\) we also show why a positivity argument for Ising and planar spins encounters a sign problem. When the same finite conjugation-closed Gram decomposition of the replicated dot product is used on all bonds, mixing copies forces an individual integrated Taylor term to have negative real part on every even cubic torus of side at least \(36\).
\end{abstract}

\section{Two questions about twists}

For a ferromagnet with \(n\ge3\) spin components, a rotation in a single
coordinate plane sees only part of the spin. We show how to use these
rotations to estimate all nonconstant Fourier modes when the inverse
temperature grows with the side of a three-dimensional torus. Rotations
mixing two independent copies would give more direct access to the
two-point function. Our second result identifies an obstruction to
proving the needed inequality for such rotations term by term.

The motivation is Biskup's Problem~8.1 \cite[p.~69]{Biskup}, posed as
\href{https://openrsi.foundation/openrsi-physics/\#commons/p/PC-013622}{PC-013622}
in Physics Commons \cite{PC}. It asks for a direct proof of the infrared
bound without reflection positivity. The classical homogeneous bound
holds at all temperatures \cite[Theorems~2.1--2.3]{FSS}. See also
\cite[Theorems~3.3 and~5.6]{Biskup} for the reflection positivity
argument. We specify the normalization below.

\subsection{The structure factor}

Let \(V_L=(\Z/L\Z)^3\), \(L\ge2\), and \(v=L^3\).
Use independent uniform probability measures on the unit sphere
\(S^{n-1}\subset\R^n\) as reference. At zero field the Gibbs density is
proportional to
\[
 \exp\left(\beta\sum_{\{x,y\}}w_{xy} S_x\cdot S_y\right),\qquad \beta>0 .
\]
Each unordered pair of distinct sites occurs once. Combine parallel
bonds by addition. Suppose \(w\) is symmetric, translation invariant
and nonnegative, with \(w_{xy}\ge a>0\) on every distinct
nearest-neighbor pair and \(\sum_y w_{xy}\le D\).
For \(k\in(2\pi/L)\Z^3\) modulo \(2\pi\Z^3\), put
\[
 c(x)=\EE[S_0\cdot S_x],\qquad
 \widehat c(k)=\sum_x c(x)e^{\ii k\cdot x},\qquad
 \lambda_w(k)=\sum_z w_{0z}(1-\cos(k\cdot z)).
\]

\begin{theorem}[Spin-wave estimate]\label{thm:wave}
For each fixed \(n\ge2\) and \(0<a\le D<\infty\),
\begin{equation}\label{eq:wave}
 \lim_{B\to\infty}\ \sup_{\substack{L\ge2,\ w\ \mathrm{as\ above}\\
                         k\ne0,\ \beta a\ge BL}}
 \left|\beta\lambda_w(k)\widehat c(k)-(n-1)\right|=0 .
\end{equation}
The error bound depends only on \(B,n,D/a\). We take the supremum
of errors over an empty family to be zero.
\end{theorem}

In particular, \(\beta\lambda_w(k)\widehat c(k)\le n\) for every
\(k\ne0\) once \(\beta a\ge B_0(n,D/a)L\). In the normalization of
PC-013622 the ordered weight \(1/(2d)\) gives the unordered weight
\(1/d\) in dimension \(d=3\). At \(L=2\) the two displacements in
each axial direction give weight \(2/d\) on their common pair. Thus
\(a=1/d,\ D=2\) work at every size. With
\(\widehat J(k)=d^{-1}\sum_{j=1}^d\cos k_j\) we obtain
\[
 \lambda_w(k)=2(1-\widehat J(k)),\qquad
 \widehat c(k)\le \frac{n}{2\beta(1-\widehat J(k))}
 \quad(k\ne0,\ \beta\ge d B_0 L).
\]
The theorem also permits, for example, an extra bond in the direction
\((1,1,1)\) at every translate for \(L\ge4\), breaking the coordinate
reflection symmetries. Neither the range nor the inverse of the
smallest positive extra weight needs a uniform bound.

\paragraph{Earlier estimates.}
The constant \(n-1\) already appears on a fixed graph. Han
\cite[Theorems~2.3, 2.5, 4.3--4.5]{Han} studies local Gaussian
domination at graph-dependent temperatures and the pinned Gaussian
limit on finite unweighted graphs. In particular,
\(\beta\EE|S_0-S_x|^2\) tends to \(n-1\) times the effective resistance.
On a fixed unweighted torus the resistance is \(2(g(0)-g(x))\) for the
mean-zero Green kernel \(g\). Fourier transformation of
\(2(1-c(x))\) thus gives the limiting value in \eqref{eq:wave} at
fixed size. The explicit size bound in Han's Theorem~4.4 concerns pair
alignment. Giuliani and Ott \cite[Theorem~1.3 and Corollary~1.5]{GO}
derive low-temperature expansions and a transverse Gaussian limit in an
infinite-volume setting, using the infrared bound. Here the error must
remain small after summing the correlations against any of a growing
number of characters, with their different Laplacian eigenvalues.

Kuang \cite[\S\S2--4]{Kuang} transfers the homogeneous estimate to
boundedly many deletions with bounded detours and to independent centered
perturbations of bounded total variance. This allows spatial variation
outside our hypotheses. Our extra interactions can occur throughout
the torus, subject to translation invariance.
Mishra and Senthilkumar \cite[Theorems~1.2--1.4]{MS} give an
argument for fixed-temperature order without reflection positivity on
groups of polynomial growth of degree at least three, including
uniformly elliptic nearest-neighbor couplings on \(\Z^3\) for \(n\ge3\).
They treat free regions and their limits and explicitly exclude periodic
boundary conditions \cite[p.~4]{MS}. Control of order alone leaves the
distribution of the fluctuations over nonzero modes undetermined.

For Ising and XY spins (\(n=1,2\)), Chen \cite{Chen} obtains the requested
constant for all sides at \(\beta\ge64d\), \(d\ge3\), with the
nearest-neighbor normalization above (\texttt{SHARP-13622.md},
Theorem~3). Section~4 there gives a strong-bond criterion for
perturbations. For the asymptotic upper bound with bounded normalized
Green trace it gives the sufficient condition
\[
 \lim_{\rho\downarrow0}\sup_{w,L,k\ne0}
 \frac{\lambda_{w\one_{\{0<w<\rho\}}}(k)}{\lambda_w(k)}=0 .
\]
Chen's \texttt{SPIN-WAVE-13622.md}, Theorem~4, (21)--(22), gives
a two-sided XY estimate and a common Gaussian coupling. Its error
bounds involve the smallest positive bond weight. In the nearest-neighbor
case the error in the normalized XY structure factor is
\(O_d(1/\beta)\) uniformly in side and mode, stronger than
\eqref{eq:wave} there. Theorem~\ref{thm:wave} treats higher spin
dimensions and requires no condition on the fraction of the symbol
carried by weak extra bonds.

\paragraph{Where the size restriction enters.}
We first confine all spins to a small spherical cap with high probability
by testing planar rotations against local flows. After pinning one spin
we bound the variance of one transverse coordinate at a time. The
longitudinal component involves squares of these coordinates. Their
conditional means can fluctuate, and a bound by their size alone loses
a factor of the volume. We separate off the diagonal of the pinned
Green kernel and estimate the error in mean square by averaging the
loss of curvature. The resulting volume cost after normalization is of
order \(v/(\beta a)^3\). The remaining variance estimates involve the
largest normalized mode with a coefficient tending to zero.

\subsection{The sign of a labeled term}

Use \(r\ge1\) independent copies, with one-site spin
\(X=(S^1,\ldots,S^r)\) in \(V=\bigoplus_{a=1}^r\R^n\) and the product
sphere reference law. Let \(P_a\) project onto copy \(a\).
Consider finitely many complex functions \(z_i\) on the support, closed
under conjugation by an index involution \(z_{\bar i}=\overline{z_i}\).
Suppose
\begin{equation}\label{eq:gram}
 \sum_i z_i(X)\overline{z_i(Y)}=X\cdot Y .
\end{equation}
Allow repetitions. For real \(\omega_i\) satisfying
\(\omega_{\bar i}=-\omega_i\), put
\begin{equation}\label{eq:twist}
 K_t(X,Y)=\sum_i e^{\ii\omega_i t}z_i(X)\overline{z_i(Y)} .
\end{equation}
A conjugation-closed complex eigenbasis of the generator of a
one-parameter orthogonal rotation supplies such a representation.
We will see that every \(z_i\) in \eqref{eq:gram} is linear on the
support. Thus we may write \(K_t(X,Y)=X^T R(t)Y\).

Orient the edges once and expand the factors
\(\exp(\beta w_e K_{t_e}(X_x,X_y))\) on \(e=(x,y)\) into powers
of the individual summands of \eqref{eq:twist}. A labeled term
specifies a nonnegative multiplicity for each label on each edge.
Its \emph{coefficient} is its integral against the product reference
law with the external phases removed. It is the product of the
one-site moments of the incident labels, conjugated at incoming ends,
times positive Taylor factors on positive-weight bonds. Its support
consists of the edges of positive multiplicity and their endpoints.

\begin{theorem}[Obstruction to termwise positivity]\label{thm:sign}
Fix \(n\ge3\), any finite \(r\), and an even cubic torus of side
\(L\ge36\) with arbitrary positive nearest-neighbor weights and
\(\beta>0\). Use the same family \eqref{eq:gram} on every edge.
If any \(z_i\) involves more than one copy, some coefficient has
strictly negative real part. Its support can be taken connected, with
each occupied edge used once, all occupied degrees two or four, and at
most four vertices of degree four.
\end{theorem}

Extra bonds may be left at order zero. Thus even nonnegativity of
the real parts of these restricted coefficients would force every
\(R(t)\) to preserve the copies. The next statement allows a different
finite family and different frequencies on every bond, writing
\(R_e(t)\) for its matrix.

\begin{corollary}[Families depending on the edge]\label{cor:row}
Fix \(n\ge3,\ r\ge2\), distinct copies \(a,b\) and \(\eta>0\).
Suppose that on every bond of one full first-coordinate row,
\begin{equation}\label{eq:row}
 \sup_{t\in\R}\|P_a R_e(t)P_b\|_{\op}\ge\eta .
\end{equation}
On every sufficiently large even cubic torus with the same positivity
assumptions on the weights and temperature, the conclusion of
Theorem~\ref{thm:sign} holds with the same support restrictions.
The size threshold depends only on \(n,r,\eta\).
\end{corollary}

Chen \cite[\texttt{PROOF-13622.md}, \S\S2--3 and~6]{Chen} gives the
two-copy argument for \(n=1,2\) and points out a negative local fourth
moment for the Cartesian combination \(S+\ii T\) in higher dimensions.
A local sign may disappear when the other sites are integrated.
We use short cycles to reduce arbitrary redundant families to
orthogonal lines. We then contract up to four fourth moments along
paths on the torus to test which copies can occur in each line.

There are related sign obstructions for other expansions. Sylvester
\cite[Proposition~3.1 and Example~3.1]{Syl} gives a negative integral on
the complete graph on five vertices for the product of
\(S_x\cdot S_y-T_x\cdot T_y\) over its edges in every dimension
\(n\ge3\). That test uses a signed kernel. In \eqref{eq:gram} both
copies enter with a plus sign. Chen \cite[Construction and Why the
reduction works in general]{GKS} disproves a coefficientwise invariant
Griffiths (GKS-2) inequality for the unnormalized covariance with
general bond-monomial interactions. Theorem~\ref{thm:sign} concerns
individual labels in a partition function with ordinary pair
interactions. It leaves the sign after summing over labels at a given
net phase undecided.

\section{From angular currents to a spherical cap}\label{sec:cap}

For the proof of Theorem~\ref{thm:wave} divide all weights by \(a\).
Write \(w\) for these scaled weights, \(b=\beta a,\ D_0=D/a\), and
\(\lambda\) for the scaled symbol, so \(b\lambda\) is unchanged from
\(\beta\lambda_w\) in \eqref{eq:wave}. Set
\[
 (\Lap h)_i=\sum_j w_{ij}(h_i-h_j),\qquad
 d_e h=h_j-h_i\quad(e=i\to j).
\]
Orient each bond once. A flow \(I\) from \(x\) to \(y\) satisfies
\(\sum_e I_e d_e h=h_y-h_x\) for every \(h\).
We use the geometry of the nearest-neighbor bonds. Translation
invariance will first enter in Section~\ref{sec:green}.

Mishra and Senthilkumar \cite[\S\S6--7, Lemmas~19.2 and~19.4,
Proposition~21.2]{MS} combine local coordinates, spatial flows,
cap events and exponential bounds on sums of planar wedges in a
multiscale argument. Here a flow between two points gives a test of
their relative rotation. To turn that test into a bound on the
distance between spins, we will work up to the first spatial scale
where alignment might fail.

\subsection{Local flows and exponential bounds}

Let \(s\ge1\) be the periodic maximum-coordinate distance from \(x\)
to \(y\). Lift the shorter displacement in each coordinate, breaking
ties deterministically. Put both sites in an axis-parallel box with
\(s+1\) sites per side in the lift. The box injects into the torus.
There is a nearest-neighbor flow in this box with
\begin{equation}\label{eq:flow}
 \|I\|_2^2\le R:=1600,\qquad \|I\|_1\le48s .
\end{equation}
Indeed, spread the mass at each endpoint uniformly over nested
subboxes containing that endpoint, of side \(1,2,4,\ldots\) capped at
\(s+1\). At a step from side \(m\) to at most \(2m\), enlarge one
coordinate interval at a time. On each line parallel to it the
old and new masses coincide in total. Transport by the cumulative
difference of their distributions along the line. Each edge carries
at most the line mass, at most \(1/m^2\). At most \(24m^3\) edges
are used over the three directions. The absolute cost is at most
\(2m\) in each direction by summing line masses. Thus over both
endpoints the sum of the \(\ell^2\) norms of all steps is at most
\(2\sqrt{24}/(1-1/\sqrt2)<40\), and the sum of the \(\ell^1\)
norms is at most \(24(s+1)\le48s\). Subtract the two flows to the
common uniform law. The construction also works for \(L=2\).

For a coordinate plane \(p<q\), write
\[
 Q_{ij}=S_i^p S_j^q-S_i^q S_j^p,\qquad
 P_{ij}=S_i^p S_j^p+S_i^q S_j^q .
\]
Replacing \(P_e\) in the interaction by
\(P_e\cos\alpha_e+Q_e\sin\alpha_e\) cannot increase the partition
function. To see this, condition on all off-plane coordinates.
The radii in the plane are fixed and the reference angles are independent
and uniform by rotational invariance, as in \cite[Lemma~2.1]{MS} and
\cite[\S1.6, (1.9)]{GM}. For \(n=2\) the radii are one.
For radii \(r_i\) and angles \(\theta_i\) the twisted edge factor is
\[
 \prod_{\pm}\exp\left(\frac{bw_{ij}r_i r_j}{2}
       e^{\pm\ii(\theta_j-\theta_i-\alpha_{ij})}\right).
\]
Expanding, angular integration keeps precisely the terms
of zero net character at every vertex. Each contributes a nonnegative
number times a phase equal to one at \(\alpha=0\). Absolute convergence
follows from boundedness and finiteness. The triangle inequality proves
the assertion. This is the one-copy version of the phase expansion in
\cite[\texttt{PROOF-13622.md}, \S2]{Chen}.

Take one of the flows \eqref{eq:flow} or a unit flow on a single
\emph{nearest-neighbor} bond. For \(|t|\le b/\sqrt R\) choose
\(\sin\alpha_e=tI_e/(bw_e)\) with nonnegative cosine on its support,
and \(\alpha_e=0\) elsewhere. The choice is possible since every used
weight is at least one. The cost in the exponent of restoring the
cosine term is at most \(t^2\sum_e I_e^2/(bw_e)\le t^2 R/b\), using
\(|P_e|\le1\) and \(1-\cos\alpha_e\le\sin^2\alpha_e\). Consequently
\[
 \EE\exp\Big(t\sum_e I_eQ_e\Big)\le e^{t^2R/b},\qquad
 \PP\Big(\Big|\sum_e I_eQ_e\Big|>u\Big)\le2 e^{-bu^2/(4R)}
 \quad(0\le u\le2\sqrt R),
\]
by taking \(t=\pm bu/(2R)\). We also have
\(\PP(S_i\cdot S_j\le-1/2)\le e^{-b/2}\) on each nearest-neighbor
bond. In fact \(\EE e^{-bw_{ij} S_i\cdot S_j}\le1\), since deleting
a ferromagnetic bond decreases the partition function. In the Taylor
expansion into Cartesian monomials, every integral vanishes by a sign
symmetry or has all powers even.

\subsection{First exit and chaining}

For \(b\ge1\) put
\[
 m_n=\binom n2,\qquad u^2=128R\log(vb)/b,\qquad
 \epsilon=\sqrt{m_n}\,u,\qquad q_0=10(m_n+1)(vb)^{-20}.
\]
Assume \(b\ge64\log(vb)\) and \(14400\epsilon^2\le1/2\).
Choose one box flow per ordered pair and the nearest-neighbor unit
flows. With probability at least \(1-q_0\),
\begin{equation}\label{eq:wedge}
 \begin{aligned}
 \Big|\sum_{e=i\to j}I_e(S_i\wedge S_j)\Big|&\le\epsilon
    &&\text{for every chosen flow},\\
 |S_i-S_j|&\le2\epsilon &&\text{for nearest neighbors }i,j .
 \end{aligned}
\end{equation}
Here the wedge has the \(m_n\) coordinates \(Q_{ij}\) and Euclidean norm.
Indeed there are at most \(v^2+3v\) flows with failure probability
at most \(2(vb)^{-32}\) per plane, and at most \(3v\) bonds with
probability at most \((vb)^{-32}\) of dot product at most \(-1/2\).
Use \(|S_i-S_j|^2=2|S_i\wedge S_j|^2/(1+S_i\cdot S_j)\) on the
remaining event.

Set
\[
 s_*=\min\{L,\lfloor(14400\epsilon^2)^{-1}\rfloor\},
 \qquad \delta=4\epsilon\lceil L/s_*\rceil .
\]
On \eqref{eq:wedge}, all pairs at distance at most \(s_*\) have
spin distance at most \(4\epsilon\). Otherwise choose the smallest
distance \(s\le s_*\) giving a violating pair \(x,y\). Every site
in its flow box is within three nearest-neighbor steps inside the
box of a site at distance at most \(s-1\) from \(x\), by moving
each extremal coordinate one step toward \(x\). Thus every spin
in the box is within \(10\epsilon\) of \(S_x\).
Write \(S_i=l_i S_x+Z_i\) with \(Z_i\perp S_x\). Then
\[
 |1-l_i|\le50\epsilon^2,\qquad |Z_i|\le10\epsilon,\qquad
 |l_j-l_i|\le10\epsilon |S_j-S_i|
\]
by subtracting the squared distances from \(S_x\). Contracting the
wedge against \(S_x\) has norm at most one and gives
\(l_iZ_j-l_jZ_i\). The difference from \(Z_j-Z_i\) equals
\((l_i-1)(Z_j-Z_i)+(l_i-l_j)Z_i\), of norm at most
\(150\epsilon^2|S_j-S_i|\le300\epsilon^3\) on the flow bonds.
Using the flow identity and \eqref{eq:flow} now gives
\[
 |Z_y|\le\epsilon+14400s\epsilon^3\le2\epsilon .
\]
As \(l_y\ge0\), this implies \(|S_y-S_x|\le\sqrt2 |Z_y|\),
a contradiction.

A shortest lifted path in the maximum-coordinate metric advances
each coordinate until its displacement is exhausted. Cutting into
segments of length at most \(s_*\) proves
\begin{equation}\label{eq:cap}
 \mathcal C=\{\max_{i,j}|S_i-S_j|\le\delta\},\qquad
 \PP(\mathcal C^c)\le q_0 .
\end{equation}
The floor in \(s_*\) costs at most a factor two when active, so
\[
 \delta\le4\epsilon(1+28800L\epsilon^2),\qquad
 \delta^2\le C_n\left(\frac{\log(vb)}b+
                       \frac{L^2\log^3(vb)}{b^3}\right).
\]
For \(b\ge BL\) and large \(B\) both terms decrease in \(b\).
At \(b=BL\) use \(\log(vb)=\log B+4\log L\) and boundedness of
\((1+\log^3 L)/L\). Thus the two initial assumptions hold eventually
and \(\delta=o_B(1)\) uniformly. We use this notation for errors
tending to zero as \(B\to\infty\), uniformly in the range of
\eqref{eq:wave}.

\section{The pinned kernel and the largest mode}\label{sec:green}

Fix a site \(o\) and rotate all spins by a common rotation depending
only on \(S_o\), sending \(S_o\) to the last coordinate vector.
By rotational invariance the remaining spins have product sphere
reference measure tilted by the Hamiltonian with this pin.
From now on \(\EE\) and \(\PP\) in the spin-wave proof refer to this
law. All Gram entries and \(\mathcal C\) are unchanged. Write
\(S_i=(Y_i,H_i)\), with \(Y_i\in\R^{n-1}\). For \(k\ne0\) let
\(f_i=e^{\ii k\cdot i}/\sqrt v\). Translation invariance before
rotation gives
\begin{equation}\label{eq:mode}
 \widehat c(k)=\EE|f^*S|^2
   =\sum_{\alpha=1}^{n-1}\EE|f^*Y^\alpha|^2+\EE|f^*H|^2 .
\end{equation}
The split on the right depends on the pin. The sum does not.

Let \(G=\Lap^+\) invert \(\Lap\) on \(\one^\perp\)
and vanish on constants. Write \(g\) for its convolution kernel.
Let \(K\) be the Dirichlet inverse of \(\Lap\) with pin \(o\),
extended by a zero row and column. Direct multiplication gives
\[
 K_{ij}=g(i-j)-g(i-o)-g(j-o)+g(0).
\]
The flow bound gives \(|h_i-h_o|^2\le R h^*\Lap h\). Apply this to
\(h=K e_i\), whose energy is \(K_{ii}\), to obtain \(K_{ii}\le R\).
Positivity gives \(|K_{ij}|\le R\) and tracing the formula above gives
\(g(0)=\tr K/(2v)\le R\).

Write \(\diag K\) for the diagonal vector and \(\circ\) for entrywise
multiplication. The estimates we need are
\begin{equation}\label{eq:green}
 f^* K f=\frac1{\lambda(k)},\qquad
 |f^*\diag K|^2=\frac4{v\lambda(k)^2},\qquad
 T_k:=f^*(K\circ K)f\le\frac{8R}{\lambda(k)} .
\end{equation}
The first two follow from \(Gf=f/\lambda(k)\) and
\(K_{ii}=2(g(0)-g(i-o))\). Expanding the square entrywise gives
\[
 T_k=\frac1v\sum_{p\ne0,k}\frac1{\lambda(p)\lambda(k-p)}
     +\frac{2g(0)}{\lambda(k)}+\frac2{v\lambda(k)^2}.
\]
Terms depending on just one index vanish against the nonconstant
character. The terms multiplying \(g(i-j)\) by \(g(i-o)\) or \(g(j-o)\)
vanish because \(|f_i|^2=1/v\) and \(g\) sums to zero. The symbol is
half a weighted sum of squared character differences, hence
\(\lambda(k)\le2\lambda(p)+2\lambda(k-p)\). This bounds the
convolution by \(4g(0)/\lambda(k)\). Finally
\(1/(v\lambda(k))\le g(0)=v^{-1}\sum_{p\ne0}1/\lambda(p)\).

Define the finite quantity \(M=\max_{k\ne0} b\lambda(k)\widehat c(k)\).
For any scalar component \(Z\) of \(S-S_o\), including \(H-1\),
\begin{equation}\label{eq:matrix}
 \EE[ZZ^T]\preceq \EE\big[((S_i-S_o)\cdot(S_j-S_o))_{ij}\big]
 \preceq (M/b) K .
\end{equation}
The first difference is a sum of positive semidefinite matrices.
For the second inequality the middle matrix can be evaluated before
rotation. In its quadratic form on \(h\), the spin coefficients become
\(h'=h-(\sum_i h_i)e_o\). They sum to zero, so the definition of
\(M\) bounds the form by \((M/b)(h')^*G h'=(M/b)h^*K h\).
Tracing \eqref{eq:matrix} against the positive matrix
\(\operatorname{Diag}(f)^*K\operatorname{Diag}(f)\), with \(f\) on
the diagonal of \(\operatorname{Diag}(f)\), yields
\begin{equation}\label{eq:product}
 \EE\|K^{1/2}(f Z)\|_2^2\le M T_k/b .
\end{equation}
Here \(f Z\) is a pointwise product. This also holds with \(\bar f\)
in place of \(f\), since \(K\) is real. We will absorb the terms
containing \(M\) after estimating both parts of \eqref{eq:mode}.

\section{One transverse coordinate at a time}

Fix \(\alpha<n\) and denote by \(W_i\) the transverse vector with
coordinate \(\alpha\) omitted. Conditional on \(W\), write
\[
 (Y_i^\alpha,H_i)=r_i(\sin\theta_i,\cos\theta_i),\qquad
 r_i=\sqrt{1-|W_i|^2},\qquad \theta_o=0 .
\]
Almost surely the radii are positive, since the reference sphere gives
zero mass to the perpendicular subspace. For \(n=2\) the conditioning
is empty. As in Section~\ref{sec:cap}, the density on the remaining
angles is proportional to
\(\exp(b\sum_{\{i,j\}}w_{ij}r_i r_j\cos(\theta_i-\theta_j))\).
With principal angles set
\[
 A=\{\max_i|W_i|\le\delta,\ \max_i|\theta_i|\le2\delta\},\qquad
 p=\PP(A^c\mid W).
\]
On \(\mathcal C\) one has \(|W_i|\le\delta\) and
\(H_i/r_i\ge H_i\ge1-\delta^2/2\), which implies \(A\) for small
\(\delta\). Thus \(\EE p\le q_0\).

\subsection{The conditional variance on a cube}

Whenever \(p<1\), denote the conditional law further restricted to \(A\)
by a subscript \(A\). This law is a smooth positive density on the cube
\([-2\delta,2\delta]^{v-1}\). Its negative log density \(V\) has
Hessian \(b\Lap_t\) on the pinned space, with weights \(w_e t_e\) where
\[
 t_e=r_i r_j\cos(\theta_i-\theta_j)
     =Y_i^\alpha Y_j^\alpha+H_i H_j,\quad
 1\ge t_e\ge\kappa:=(1-\delta^2)\cos(4\delta)\ge1-9\delta^2\ge1/2 .
\]
Write \(K_t\) for the corresponding pinned inverse of \(\Lap_t\).
We need both forms of the Brascamp--Lieb variance bound \cite{BL},
\begin{equation}\label{eq:bl}
 \Var_A F\le b^{-1}\EE_A[(\nabla F)^*K_t\nabla F]
      \le (b\kappa)^{-1}\EE_A[(\nabla F)^*K\nabla F] .
\end{equation}
The first inequality retains the actual curvature at each configuration.
For complex \(F\) we use \(\Var F=\EE|F-\EE F|^2\).

Here is a proof on the cube. Write \(d\mu\) for the normalized density
proportional to \(e^{-V}\), and \(\mathcal D u=\Delta u-\nabla V\cdot\nabla u\).
For a finite real Neumann cosine series \(u\), integration by parts gives
\[
 \int|\mathcal D u|^2\,d\mu
 =\int\big(\|\nabla^2u\|_{\mathrm F}^2+
        \nabla u\cdot(\nabla^2V)\nabla u\big)\,d\mu .
\]
Indeed integrate once against \(\nabla u\), commute each derivative past
\(\mathcal D\), then integrate by parts on each derivative of \(u\).
On a flat face the normal derivative and its tangential derivatives
vanish. Hence the boundary term \(\nabla u\cdot\partial_\nu\nabla u\)
is zero there.

The images \(\mathcal D u\) are dense in the mean-zero subspace of
\(L^2(\mu)\). If a real \(F_0\) annihilates these images, put
\(h=F_0 e^{-V}\). In Lebesgue measure,
\(\int h\Delta u=\int h\nabla V\cdot\nabla u\).
For a finite cosine projection \(u\) of \(h\), the left side equals
\(-\|\nabla u\|_2^2\), so \(\|\nabla u\|_2\le\|h\nabla V\|_2\).
Exhausting the basis gives \(h\in H^1\) and hence \(F_0\in H^1\),
since \(V\) is smooth on the fixed closed cube. Now
\(\int\nabla F_0\cdot\nabla u\,d\mu=0\) extends to \(u=F_0\)
by density of cosine series in \(H^1\) via even periodic extension.
Thus \(F_0\) is constant.

Finally integrate \(F\) against \(\mathcal D u\). In the integral of
\(\nabla F\cdot\nabla u\) use Cauchy--Schwarz with \(b\Lap_t\) and
its inverse pointwise and then in the integral. The preceding identity
bounds \(\int\nabla u\cdot b\Lap_t\nabla u\,d\mu\) by
\(\|\mathcal D u\|_{L^2(\mu)}^2\). No derivative acts on the inverse.
Taking the supremum over nonzero images normalized in \(L^2(\mu)\)
gives the first bound in \eqref{eq:bl}. The second follows by
\(K_t\preceq K/\kappa\). Apply the proof to real and imaginary
parts separately for complex \(F\).

For later use, uniformly in \(i\) and \(1\le j\le4\),
\begin{equation}\label{eq:mom}
 \EE\|Y_i\|^{2j}\le \cM_j:=(n-1)^j(A_j b^{-j}+q_0).
\end{equation}
Here \(A_1=2R\) and \(A_j=(j^2+1)2R A_{j-1}\) for \(j\ge2\).
Indeed \(Y_i^\alpha\) has zero cube mean by simultaneous negation
of the angles. Its derivative is \(H_i e_i\) off the pin, giving
second moment at most \(2R/b\) by \eqref{eq:bl}. For its \(j\)-th power,
\eqref{eq:bl} bounds the variance by \(j^2(2R/b)\) times the
\((2j-2)\)-th moment. Cauchy--Schwarz bounds the squared mean by the
second moment times that same \((2j-2)\)-th moment. Induct inside
the cube, using \(|Y_i^\alpha|\le1\) on its complement only at the
end. Average over \(W\) and use convexity to sum the scalar bounds.

\subsection{The conditional mean of a square}\label{sec:mean}

Put \(U_i=(Y_i^\alpha)^2\) and \(m_i=\EE[U_i\mid W]\). We claim
\begin{equation}\label{eq:mean}
 \|m_i-K_{ii}/b\|_{L^2}
 \le e_b:=(1+4R)\sqrt{q_0}+(8R/b)\sqrt{\cM_2}.
\end{equation}
This estimate uses the first bound in \eqref{eq:bl}. Replacing the
curvature everywhere by its minimum would retain the logarithm in
the size of the cap.

Let \(h=K e_i\). Testing the deterministic flow with entries
\(w_e d_e h\) against \(z=K_t e_i\) on \(A\) gives
\[
 z_i^2=\Big(\sum_e w_e d_e h\,d_e z\Big)^2
 \le\Big(\sum_e w_e(d_e h)^2/t_e\Big)z_i.
\]
Here \(z_i=(K_t)_{ii}>0\) off the pin, and the pin case is trivial.
Since \(1/t_e\le1+2(1-t_e)\),
\[
 (K_t)_{ii}\le K_{ii}+2\sum_e w_e(d_e h)^2(1-t_e).
\]
Use \eqref{eq:bl} on \(Y_i^\alpha\), whose cube mean is zero, and
multiply by \(1-p\). Bounding \(U_i\) by one outside gives
\[
 m_i-K_{ii}/b\le p+\frac2b\sum_e w_e(d_e h)^2
                  \EE[\one_A(1-t_e)\mid W] .
\]
The bound also holds at \(p=1\). On \(A\), \(H_x,H_y>0\), so
for \(e=\{x,y\}\),
\[
 1-t_e\le (1-H_x)+(1-H_y)+|Y_x^\alpha Y_y^\alpha|
     \le \tfrac32(\|Y_x\|^2+\|Y_y\|^2).
\]
Each conditional expectation in the sum therefore has \(L^2\) norm
at most \(3\sqrt{\cM_2}\) by conditional Jensen and \eqref{eq:mom}.
Since \(\sum_e w_e(d_e h)^2=K_{ii}\le R\) and
\(\|p\|_{L^2}\le\sqrt{q_0}\), the positive part of the difference in
\eqref{eq:mean} has norm at most
\(\sqrt{q_0}+(6R/b)\sqrt{\cM_2}\).

For the other direction use angular integration by parts on the
\emph{full} conditional torus, avoiding face terms. Compare Chen's
angular identity \cite[\texttt{SPIN-WAVE-13622.md}, (23)]{Chen}.
For real \(h\) with \(h_o=0\), define
\[
 Q(h)=\sum_{\{x,y\}}w_{xy}r_xr_y\sin(\theta_x-\theta_y)(h_x-h_y).
\]
Differentiate along \(\theta\mapsto\theta+t h\), first testing against
\(Y_i^\alpha\) and then against \(Q(h)\). This gives
\begin{equation}\label{eq:ward}
 \begin{aligned}
 b\EE[Q(h)Y_i^\alpha\mid W]&=h_i\EE[H_i\mid W],\\
 b\EE[Q(h)^2\mid W]&=\EE\Big[\sum_e w_e t_e(d_e h)^2\ \Big|\ W\Big]
                     \le h^T\Lap h .
 \end{aligned}
\end{equation}
Here \(t_e=r_xr_y\cos(\theta_x-\theta_y)\) on the whole angular
torus. With \(h=K e_i\), Cauchy--Schwarz gives
\(m_i\ge K_{ii}(\EE[H_i\mid W])^2/b\).
Using \(1-s^2\le2(1-s)\), we obtain
\[
 K_{ii}/b-m_i\le(2R/b)\EE[1-H_i\mid W].
\]
On \(\mathcal C\), \(1-H_i\le\|Y_i\|^2\), and elsewhere \(1-H_i\le2\).
Thus the negative part has norm at most
\((2R/b)(\sqrt{\cM_2}+2\sqrt{q_0})\). Adding the bounds and using
\(b\ge1\) proves \eqref{eq:mean}.

\section{Closing the Fourier estimates}\label{sec:close}

\subsection{Transverse and longitudinal modes}

Use \eqref{eq:bl} on \(f^*Y^\alpha\), of mean zero on the cube and
with derivative entries \(\bar f_i H_i\) off the pin. Multiply by the
conditional cube probability and average. The indicator can then be
dropped in the nonnegative \(K\) quadratic form. On the complement
\(|f^*Y^\alpha|^2\le v\). The \(L^2\) triangle inequality, splitting
\(H=1+(H-1)\), and \eqref{eq:green}, \eqref{eq:product} give
\begin{equation}\label{eq:trans}
 \EE|f^*Y^\alpha|^2
 \le\frac1{b\kappa}\left(\frac1{\sqrt{\lambda(k)}}+
                   \sqrt{\frac{M T_k}{b}}\right)^2+v q_0 .
\end{equation}

To estimate the longitudinal mode we first bound \(f^*U\), keeping
the variance and the squared mean conditional on \(W\) separate.
For the conditional variance center at the cube mean if \(p<1\),
and at zero otherwise. The complement costs at most \(4vp\).
On the cube the derivative entries are
\(2\bar f_iY_i^\alpha H_i\) off the pin. Split
\(Y^\alpha H=Y^\alpha+Y^\alpha(H-1)\), at a cost of two in the
squared norm. Use \eqref{eq:product} on the first piece. On
\(\mathcal C\), \(|Y_i^\alpha(H_i-1)|^2\le\|Y_i\|^6\), and off
\(\mathcal C\) this error is at most four. As \(|K_{ij}|\le R\),
the expected quadratic form of the second piece is bounded by
\(R\|f\|_1^2(\cM_3+4q_0)\) by Cauchy--Schwarz on each pair.

For the conditional mean, \eqref{eq:mean} gives
\(\|f^*(m-\diag K/b)\|_{L^2}\le\sqrt v\,e_b\).
Use the second identity in \eqref{eq:green} for the diagonal.
Adding these estimates yields
\begin{equation}\label{eq:square}
 \begin{aligned}
 \EE|f^*U|^2\le P_k:={}&
 \frac8{b\kappa}\left(\frac{M T_k}{b}+R v(\cM_3+4q_0)\right)+4v q_0\\
 &+\frac8{v b^2\lambda(k)^2}+2v e_b^2 .
 \end{aligned}
\end{equation}
Finally,
\[
 H_i=1-\tfrac12\|Y_i\|^2-\tfrac12(1-H_i)^2,\qquad
 \EE(1-H_i)^4\le\cM_4+16q_0 .
\]
The constant disappears at \(k\ne0\). Cauchy--Schwarz over the
\(n-1\) transverse coordinates and then over sites for the remainder
gives
\begin{equation}\label{eq:long}
 \EE|f^*H|^2\le \tfrac12(n-1)^2 P_k+\tfrac12v(\cM_4+16q_0).
\end{equation}

\subsection{Uniformity in side and momentum}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:wave}]
Multiply \eqref{eq:square} and \eqref{eq:long} by \(b\lambda(k)\).
Using \(\lambda(k)T_k\le8R\), \(1/(v\lambda(k))\le R\),
\(\lambda(k)\le2D_0\), and \eqref{eq:mom}, \eqref{eq:mean}, we get
\[
 b\lambda(k)\EE|f^*H|^2
 \le C_{n,D_0}\left(\frac{1+M}b+\frac v{b^3}+bv q_0\right).
\]
In particular \(bv e_b^2\le C_n(bv q_0+v/b^3)\). The transverse
bound \eqref{eq:trans} after multiplication is at most
\(\kappa^{-1}(1+\sqrt{8RM/b})^2+2D_0 bv q_0\) per component.
Summing in \eqref{eq:mode} and maximizing gives
\[
 M\le n-1+C_{n,D_0}\big((b^{-1/2}+\delta^2)(1+M)+bv q_0+v/b^3\big).
\]
For \(b\ge BL\) we have \(v/b^3\le B^{-3}\), \(bv q_0=o_B(1)\)
and \(\delta=o_B(1)\). Since \(M\) is finite in each volume we
can absorb its vanishing coefficient, giving \(M\le n-1+o_B(1)\).

For the reverse inequality take \(h=(f-f_o\one)/\lambda(k)\)
in \eqref{eq:ward}. Extend the first identity by linearity and
add the energy bounds for the real and imaginary parts. After
averaging over \(W\),
\[
 b\EE[Q(h) f^*Y^\alpha]=\sum_i h_i\bar f_i\EE H_i,\qquad
 b\EE|Q(h)|^2\le h^*\Lap h=1/\lambda(k).
\]
The sum differs from \(1/\lambda(k)\) by at most
\((\delta^2+4q_0)/\lambda(k)\), since \(\sum_i|h_i f_i|\le2/\lambda(k)\)
and \(1-\EE H_i\le\delta^2/2+2q_0\) by \eqref{eq:cap}.
Cauchy--Schwarz gives
\(b\lambda(k)\EE|f^*Y^\alpha|^2\ge(1-\delta^2-4q_0)^2\)
for large \(B\). Sum over the transverse coordinates and use
nonnegativity of the longitudinal contribution.
\end{proof}

The cap alone needs less cooling. At \(b_0=B L^{2/3}\log v\) we have
\(\log(vb_0)\le C(1+\log B)\log v\) for large \(B\). The bound
on \(\delta^2\) in Section~\ref{sec:cap} then tends to zero uniformly
for \(b\ge b_0\), by the same monotonicity. But
\(v/b_0^3=L/(B^3\log^3 v)\) is unbounded in \(L\) at fixed \(B\).
The estimate for the squares is a separate restriction.

\section{Why mix independent copies?}\label{sec:mix}

We return to the original unscaled weights. To see the difference
between a rotation in a single spin and one mixing copies, take
\(X=(S,T)\), \(Y=(S',T')\) and consider Chen's two-copy twist
\cite[\texttt{PROOF-13622.md}, \S\S2--3]{Chen},
\begin{equation}\label{eq:rotation}
 K_t(X,Y)=(S\cdot S'+T\cdot T')\cos t+(S\cdot T'-T\cdot S')\sin t .
\end{equation}
Suppose the twisted partition function were maximal at zero.
For real skew \(A\) supported on the edges, choose
\(t_{xy}=sA_{xy}/w_{xy}\). Writing \(C_{xy}=\EE[S_x\cdot S_y]\)
for the unpinned single-copy Gibbs correlation, the second derivative
test at \(s=0\) would imply
\begin{equation}\label{eq:current}
 \frac{\beta}{n}\tr(A^T C A C)
 \le 2\sum_{\{x,y\}}\frac{A_{xy}^2}{w_{xy}}C_{xy}.
\end{equation}
Indeed the derivative of the exponent is
\(\beta\sum_{x,y}A_{xy}S_x\cdot T_y\) with \emph{ordered} indices
at zero. The two copies are then independent. Isotropy gives
\(\EE[S_x S_y^T]=C_{xy} I/n\), so the expected square of the
derivative is \(\beta^2\tr(A^T C A C)/n\). The expected second
derivative of the exponent is
\(-2\beta\sum_{\{x,y\}} A_{xy}^2 C_{xy}/w_{xy}\).
All differentiations are in finite volume on compact spaces.
A rotation within a single spin does not supply the factorization
into two independent two-point functions.

Real nonnegative coefficients in the labeled expansion would give
maximality by the triangle inequality and absolute convergence.
Chen's examples \cite[\texttt{PROOF-13622.md}, \S2]{Chen} show
how this works for \(r=2\) and \(n=1,2\). For \(n=1\),
\(a=e^{-\ii\pi/4}(S+\ii T)\) is uniform on the fourth roots of
unity scaled by \(\sqrt2\). Thus every mixed moment of \(a,\bar a\)
is nonnegative, and \eqref{eq:rotation} equals
\(\operatorname{Re}(e^{-\ii t}\bar a_x a_y)\) on an edge.
For \(n=2\), represent the spins by unit complex numbers \(z,w\)
and put
\[
 a=(z+w)/\sqrt2,\qquad d=(z-w)/(\ii\sqrt2).
\]
With independent uniform angles \(u,p\), the pair
\(z=e^{\ii(u+p)},\,w=e^{\ii(u-p)}\) has product uniform law by
its Fourier characters. Then \((a,d)=\sqrt2 e^{\ii u}(\cos p,\sin p)\).
Mixed moments of these variables and their conjugates vanish unless
the conjugated and unconjugated total powers agree and both
trigonometric powers are even. In that case they are nonnegative.
Rotating the second copy globally by \(\pi/2\) turns
\eqref{eq:rotation} into
\(\operatorname{Re}(e^{\ii t}\bar a_x a_y+e^{-\ii t}\bar d_x d_y)\),
since the cross term becomes
\(-\operatorname{Im}(\bar z_xw_y+\bar w_xz_y)\).
In both real-part expansions use each function and its conjugate
scaled by \(1/\sqrt2\) in \eqref{eq:gram}.

For \(n\ge3\), even the weaker hypothesis of nonnegative real parts
of all individual coefficients fails for any such representation of
\eqref{eq:rotation}. We prove this by showing that the sign hypothesis
forces all labels into single copies. The argument uses only short
cycles and connected tests of at most four fourth moments.

\section{From labeled cycles to orthogonal lines}\label{sec:cycles}

Suppose all coefficients with the support restrictions of
Theorem~\ref{thm:sign} have nonnegative real part. Throughout this
proof \(\EE_0\) denotes expectation under the product reference law.
Delete identically zero functions. By \eqref{eq:gram}, any real
linear dependence among support vectors holds among their images
under \(X\mapsto(z_i(X))_i\), as seen by taking squared norms.
The support spans \(V\) since flipping just one copy isolates its
direction. Thus the map extends to a real-linear isometry and
\begin{equation}\label{eq:frame}
 z_i(X)=\sqrt{c_i}\,v_i^T X,\qquad c_i>0,\qquad
 \|v_i\|=1,\qquad v_{\bar i}=\bar v_i,\qquad
 \sum_i c_i v_i v_i^*=I .
\end{equation}
Here \(v_i\) lies in the complexification of \(V\), transpose gives
bilinear pairing and star denotes conjugate transpose. The matrix
identity follows from \eqref{eq:gram} on a spanning set. In particular
every labeled expansion above is absolutely convergent.

\subsection{Cycle tests}

Set \(g_{ij}=v_i^* v_j\). On an oriented simple cycle the coefficient
for a sequence of labels is a positive multiple of the cyclic
product of the successive \(g_{ij}\), since
\(\EE_0\overline{z_i}z_j=\sqrt{c_i c_j}\,g_{ij}/n\).
When traversing a bond backwards use the conjugate label. Consecutive
duplication of a label inserts \(g_{ii}=1\). Thus rectangles of
perimeter \(4,6,10\) test all fourfold products and the first three
powers of all threefold products. Each has nonnegative real part.

The graph joining labels of nonzero inner product is a union of
cliques. Otherwise we could find \(g_{jk}=0\) with
\(g_{ji}g_{ik}\ne0\), in which case \eqref{eq:frame} gives
\[
 0=g_{jk}g_{ki}g_{ij}=\sum_l c_l g_{jl}g_{lk}g_{ki}g_{ij}.
\]
Every term has nonnegative real part and the term \(l=i\) is
strictly positive.

Suppose one component spans complex dimension \(D'\ge2\).
Within the component \(\sum_l c_l=D'\) by tracing the restricted
identity and \(\sum_l c_l|g_{jl}|^2=1\).
Take \(j,k\) attaining the smallest modulus \(u>0\) there, so
\(u^2\le1/D'\le1/2\). Every triangle product \(g_{jl}g_{lk}g_{kj}\)
has principal argument of magnitude at most \(\pi/6\). The first,
second and third powers successively restrict it to \(\pi/2,\pi/4\)
and \(\pi/6\). For \(x_l=|g_{jl}|\), \(y_l=|g_{lk}|\) in \([u,1]\)
we have \((x_l-u y_l)(y_l-u x_l)\ge0\). Consequently
\[
 u=\frac1u\sum_l c_l\operatorname{Re}(g_{jl}g_{lk}g_{kj})
 \ge\frac{\sqrt3}{2}\sum_l c_l x_l y_l
 \ge\frac{\sqrt3\,u}{1+u^2}>u .
\]
Hence each component spans one line. The lines are orthogonal and
conjugation permutes them. Choose unit vectors \(e_i\) conjugately
on paired lines and real on invariant lines. They form an orthonormal
basis. We now use its indices and \(z_i=e_i^T X\) for moments.
Any edge label in this basis can be realized up to a positive
factor by an original label on its line, since the two endpoints
receive conjugate scalar multipliers.

\subsection{Realizing fourth-moment tests}\label{sec:ports}

Place four labels at each of at most four abstract vertices. Pair
the occurrences into edges with conjugate labels at their ends,
allowing loops and multiple edges. Whenever the multigraph is
connected, the product of its one-site fourth moments has nonnegative
real part. We give the embedding to keep track of the size and
support restrictions.

Use centers \((10j,0,0)\), \(0\le j\le3\). In the plane of height
zero, draw four paths out of each center, disjoint except at that
center. In relative coordinates two go directly to \((1,0)\) and
\((-1,0)\). Two go first to \((0,1)\) and \((0,-1)\), then along
those rows to \((2,1)\) and \((-2,-1)\), respectively. These
endpoints all have distinct first coordinates across all centers.
Give each paired edge its own height from \(1\) to \(8\). Go
vertically from its two endpoints to that height, then at fixed
first coordinates to the row of second coordinate \(4\), and across
this row to connect the paths. No other vertical segment meets this
connection. The construction also works for a loop. The ranges
\([-2,32],[-1,4],[0,8]\) fit in the torus after translation.

Propagate a label along each path, conjugating on bonds facing the
opposite direction. Each interior vertex contributes
\(\EE_0|z_i|^2=1/n>0\). Each occupied bond occurs once. Thus the
hypothesis indeed tests the real part of the product, without
requiring single fourth moments to be real.

\section{What the fourth moments force}\label{sec:fourth}

We next show that the basis splits into subspaces which share their
mass equally among certain groups of copies. A second use of the sign
tests will force every group to have size one.

\subsection{Two projections}

Let \(q_{ij}(a)=e_i^T P_a e_j\), so \(e_i^T e_j=\delta_{i\bar j}\).
For one uniform sphere the covariance is \(I/n\). Rotational
invariance makes the fourth moment polynomial on real vectors a
multiple of the fourth power of the norm. Polarization gives the
three Euclidean pairings, each with coefficient \(1/[n(n+2)]\)
by double tracing and using unit length. Independence across copies
therefore gives
\begin{equation}\label{eq:fourth}
 \EE_0 z_i z_j z_k z_l
 =\sum_{(uv)(st)}
 \left(\frac{\delta_{u\bar v}\delta_{s\bar t}}{n^2}
       -\xi\sum_a q_{uv}(a)q_{st}(a)\right),\qquad
 \xi=\frac{2}{n^2(n+2)} .
\end{equation}
The sum runs over the three pairings of the four positions, retaining
multiplicities. The correction replaces the covariance pairings on
one copy by the actual fourth moment there.

Call a pair \((i,j)\) unbalanced if \(j\ne\bar i\). For such a
pair put \(a_k=\EE_0 z_i z_j z_k\overline{z_k}\).
Since \(\sum_k|z_k|^2=r\), we have \(\sum_k a_k=0\).
Section~\ref{sec:ports} gives
\(\operatorname{Re}(a_k\bar a_l)\ge0\) by joining two vertices
along the \(i,j\) labels and adding a loop at each vertex.
Expanding \(|\sum_k a_k|^2=0\) forces even the diagonal terms
\(|a_k|^2\) to vanish.

For a conjugation orbit \(B\) of basis indices let
\(E_B=\sum_{k\in B}e_ke_k^*\), a real orthogonal projection of rank
\(|B|\le2\). Let \(\mathcal D\) be the real span of these projections.
On real symmetric matrices with trace inner product, define orthogonal
projections
\[
 \Psi(Y)=\sum_a P_a YP_a,\qquad
 \Omega(Y)=\frac1n\sum_a\tr(P_aY)P_a .
\]
Their ranges are nested, \(\operatorname{ran}\Omega\subset
\operatorname{ran}\Psi\). Sum \eqref{eq:fourth} with \(l=\bar k\)
over \(k\in B\). For \(j\ne\bar i\), each moment vanishes as just
proved and the covariance pairings vanish. The first correction
contracts to \(\sum_a q_{ij}(a)\tr(P_a E_B)\). The two others each
give \(e_i^T\sum_a P_a E_B P_a e_j\) because \(E_B\) is real. Thus
\begin{equation}\label{eq:zeros}
 e_i^T(n\Omega+2\Psi)(E_B)e_j=0\qquad(j\ne\bar i).
\end{equation}
Conjugating the first index shows that the matrix is diagonal in the
Hermitian basis. Reality gives equal eigenvalues on conjugate vectors,
so the matrix lies in \(\mathcal D\). This proves invariance of
\(\mathcal D\) under \(n\Omega+2\Psi\). On the range of \(\Omega\),
its orthogonal complement within the range of \(\Psi\), and the
kernel of \(\Psi\), this operator has respective values \(n+2,2,0\).
Polynomial interpolation gives invariance under both projections
separately.

\subsection{Grouping the copies}

The image of \(\mathcal D\) under \(\Psi\) is its subalgebra of
matrices commuting with every \(P_a\). Partition the orbits \(B\)
according to equality of their diagonal values for every matrix in
this subalgebra. A single linear combination separates distinct classes
by avoiding finitely many proper hyperplanes. Interpolation supplies
each class indicator. Call each union of indices in a class a sector
\(\Gamma\), and put
\(E_\Gamma=\sum_{B\subset\Gamma}E_B,\ d_\Gamma=\tr E_\Gamma\).
Projecting onto the span of these mutually orthogonal indicators gives
for \(B\subset\Gamma\)
\begin{equation}\label{eq:block}
 \Psi(E_B)=\frac{|B|}{d_\Gamma}E_\Gamma,\qquad
 P_a E_B P_a=\frac{|B|}{d_\Gamma}P_a E_\Gamma .
\end{equation}
Here \(E_\Gamma\) commutes with all \(P_a\). It follows that
\(s_{a\Gamma}=\operatorname{rank}(P_a E_\Gamma)\le |B|\le2\) and
\begin{equation}\label{eq:omega}
 \Omega(E_B)=\frac{|B|}{n d_\Gamma}\sum_a s_{a\Gamma}P_a .
\end{equation}
This matrix also belongs to the subalgebra. It acts as a scalar on
\(\Gamma\), so all positive \(s_{a\Gamma}\) have a common value
\(s_\Gamma\). Call those copies active on \(\Gamma\). If a second
sector \(\Delta\) shares any active copy, the scalar on \(\Delta\)
in \eqref{eq:omega} is positive. Thus every copy active on \(\Delta\)
is active on \(\Gamma\). Interchanging the sectors gives equality
of their active sets.

The copies therefore split into disjoint groups, each the common
active set for a collection of sectors. In a group of \(m\) copies,
\begin{equation}\label{eq:ranks}
 d_\Gamma=m s_\Gamma,\qquad 1\le s_\Gamma\le2,\qquad
 \sum_{\Gamma\ \mathrm{in\ group}}s_\Gamma=n,\qquad
 q_{i\bar i}(a)=1/m
\end{equation}
for every \(i\in\Gamma\) and active \(a\). Indeed, the ranks in a
copy sum to \(n\). Taking traces in \eqref{eq:block} gives
\(\tr(P_a E_B)=|B|/m\), and conjugate vectors contribute equally.

\subsection{Three sectors give a negative trace}

Assume a group has \(m\ge2\) copies. It contains at least two
sectors since \(n\ge3\). In each sector form the matrix \(F_\Gamma\)
with rows the ordered unbalanced pairs \((i,j)\) in \(\Gamma\) and
columns the active copies, with entries \(q_{ij}(a)/\sqrt{s_\Gamma}\).
Then
\begin{equation}\label{eq:pi}
 F_\Gamma\one=0,\qquad F_\Gamma^* F_\Gamma
 =I_m-\one\one^T/m=:\Pi .
\end{equation}
The first identity uses \(\sum_a P_a=I\). For the second,
the sum of \(\overline{q_{ij}(a)}q_{ij}(c)\) over all ordered
\(i,j\in\Gamma\) is the Hilbert--Schmidt pairing of
\(P_a E_\Gamma\) with \(P_c E_\Gamma\), namely
\(s_\Gamma\delta_{ac}\), since conjugation permutes the basis
in \(\Gamma\). The omitted balanced rows contribute
\(d_\Gamma/m^2=s_\Gamma/m\) by \eqref{eq:ranks}.

Write \(Z_p=z_i z_j\) for an unbalanced row \(p=(i,j)\).
For distinct sectors in this group let \(M_{\Gamma\Delta}\)
have entries \(\EE_0 Z_p\overline{Z_t}\) indexed by their
respective rows \(p,t\). All cross-sector \(q\)'s vanish since
\(E_\Gamma\) commutes with \(P_a\), and the covariance pairings
also vanish. Hence only one contraction in \eqref{eq:fourth} remains,
\begin{equation}\label{eq:cross}
 M_{\Gamma\Delta}=-\xi\sqrt{s_\Gamma s_\Delta}\,F_\Gamma F_\Delta^* .
\end{equation}
For three distinct sectors \(\Gamma,\Delta,\Lambda\), cycling the
trace and using \eqref{eq:pi} gives
\[
 \tr(M_{\Gamma\Delta}M_{\Delta\Lambda}M_{\Lambda\Gamma})
 =-\xi^3 s_\Gamma s_\Delta s_\Lambda (m-1)<0.
\]
Each summand in the trace has nonnegative real part by
Section~\ref{sec:ports}. Its graph is a triangle with two edges on
each side, propagating the two labels of the common row. We are left
with exactly two sectors.

\subsection{Two sectors force too few rows}

For either sector \(\Gamma\), insert the other sector \(\Delta\)
between two factors in \eqref{eq:cross}. Since \(F_\Gamma\Pi=F_\Gamma\),
\begin{equation}\label{eq:insert}
 s_\Gamma F_\Gamma F_\Gamma^*
 =\frac{M_{\Gamma\Delta}M_{\Delta\Gamma}}{\xi^2 s_\Delta}.
\end{equation}
Take two unbalanced rows \((i,j),(k,l)\) of \(\Gamma\) with distinct
unordered pairs, counting multiplicity. For
\(M'=\EE_0 z_i z_j\overline{z_k z_l}\), let \(B_1,B_2,B_3\)
be the three contractions \(\sum_a q_{uv}(a)q_{st}(a)\) on the
positions \(i,j,\bar k,\bar l\) in \eqref{eq:fourth}.
Both pairs cannot be balanced in any pairing, since this would
require equality of the unordered rows. Thus \(M'=-\xi\sum_h B_h\).
If exactly one pair is balanced, then \(B_h=0\) by the constant
\(1/m\) in \eqref{eq:ranks} and the zero sum in \eqref{eq:pi}.
If both are unbalanced, set \(p=(u,v)\), \(p'=(\bar s,\bar t)\).
Then \(B_h\) is entry \(p,p'\) of the left side of \eqref{eq:insert},
a positive constant times
\begin{equation}\label{eq:bridge}
 \sum_{w\ \mathrm{row\ of}\ \Delta}
 \EE_0[Z_p\overline{Z_w}]\,\EE_0[Z_w\overline{Z_{p'}}] .
\end{equation}
Each product has two vertices joined by the two labels of \(w\).
The four remaining labels are exactly the original four positions.

It follows that
\(\operatorname{Re}(M'\overline{B_h})\ge0\) and
\(\operatorname{Re}(B_g\overline{B_h})\ge0\) for every \(g,h\).
Indeed, expand the nonzero contractions by \eqref{eq:bridge} and
join each external position to its conjugate in the other factor.
The first test uses three vertices and the second uses four. Each
graph is connected even if the pairings of the external positions
differ, and Section~\ref{sec:ports} applies term by term. Thus
\[
 0\le\operatorname{Re}\Big(M'\overline{\sum_h B_h}\Big)
   =-\xi\Big|\sum_h B_h\Big|^2\le-\xi\sum_h |B_h|^2 .
\]
The contraction for \((i,j),(\bar k,\bar l)\) vanishes in particular,
giving Hermitian orthogonality of the two rows.

The nonzero unordered rows are therefore mutually orthogonal in
the zero-sum hyperplane, so there are at most \(m-1\). Every index
\(i\in\Gamma\) occurs in at least one such row, since for any
active \(a\)
\[
 \sum_{\substack{j\in\Gamma\\j\ne\bar i}}|q_{ij}(a)|^2
 =e_i^T P_a E_\Gamma P_a\bar e_i-\frac1{m^2}
 =\frac1m-\frac1{m^2}>0 .
\]
At most two indices occur per unordered row. Thus
\(m s_\Gamma=d_\Gamma\le2(m-1)\), forcing \(s_\Gamma=1\).
This holds in both sectors, contrary to the sum \(n\ge3\)
in \eqref{eq:ranks}. Every group is a single copy. Hence all
basis vectors, and by Section~\ref{sec:cycles} all original labels,
belong to single copies. This proves Theorem~\ref{thm:sign}.

\section{Different labels on different bonds}\label{sec:row}

\begin{proof}[Proof of Corollary~\ref{cor:row}]
Suppose the conclusion fails along a sequence of even sides tending
to infinity. Each edge has a frame \eqref{eq:frame} with weights
summing to \(D_1=nr\). On a row edge,
\(R_e(t)=\sum_i e^{\ii\omega_i t}c_i v_i v_i^*\), with the edge
index on the right suppressed. Set \(h(v)=\|P_a v\|\|P_b v\|\).
By \eqref{eq:row} and the triangle inequality,
\(\sum_i c_i h(v_i)\ge\eta\).

We first reduce to tuples of bounded length for a compactness
argument. On each row edge take the convex combination with
weights \(c_i/D_1\) of the points
\[
 \big(\operatorname{Re}(v_i v_i^*),h(v_i)\big).
\]
Its first component is \(I/D_1\) and its second at least
\(\eta/D_1\). Preserve both components using at most
\(D_1(D_1+1)/2+2\) original points and new convex weights.
Whenever there are more, move the weights along a nonzero affine
dependence until a weight vanishes, and repeat. Padding with
zero weights on repeated points gives an ordered tuple of complex
unit vectors and weights in a fixed compact set.

Translate the row to the first axis. Consider possible marked
edges from first coordinate \(100,110,\ldots\) up to \(L-3\) to
its successor, using conjugation to reverse a label if necessary.
Along a subsequence we can mark nine edges whose tuples tend to a
common limit. Indeed, cover the compact set by finitely many balls
of radius \(1/j\), take a sufficiently large side to obtain nine
tuples in one ball, and pass to a convergent subsequence of the
first tuples as \(j\to\infty\).

Write \(v_i,p_i\) for the limiting directions and convex weights,
omitting zero weights. Use both \(v_i,\bar v_i\), each with frame
weight \(D_1p_i/2\). This finite conjugation-closed frame resolves
the identity by the preserved real matrix component. At least one
vector mixes the two copies since \(\sum_i p_i h(v_i)\ge\eta/D_1\).
Both directions of every surviving conjugate pair are limits of
available original directions on each of the nine marked edges.

We transfer the sign tests to this limiting family. The cycle argument
requires abstract cycles of lengths \(3,4,6,9\), with no padding
needed for odd lengths. The fourth-moment tests require at most
four vertices of degree four, hence at most eight edges.
Assign a distinct marked edge to each abstract edge and prescribe
an original label on it with the desired limiting direction, conjugated
if needed. Connect its two endpoints to the corresponding abstract
vertices by paths of unmarked bonds. Specifically, place the vertices
at \((10j,0,0)\), \(0\le j\le8\), using two or four paths out of
each center as in Section~\ref{sec:ports}. Their endpoints have
distinct first coordinates between \(-2\) and \(82\), and the marked
endpoints have distinct first coordinates at least \(100\). The
last marked start is even and at most \(L-4\), so the last endpoint
is at most \(L-3\). This prevents any identification across the seam.
Allocate a separate positive height to each connection from a path
endpoint to a marked endpoint, at most \(18\) heights. Use vertical
segments and the row of second coordinate \(4\) at that height as
before. The paths are disjoint except at the prescribed abstract
vertices. Even an odd abstract cycle can thus be tested on an even
torus by subdivision.

Sum at zero twist over labels on every unmarked path bond, keeping
one occurrence per bond. Each sum gives the dot product by
\eqref{eq:gram}. Integrating the degree-two sites, including the
marked endpoints, propagates the prescribed directions to the
abstract vertices by \(\EE_0 XX^T=I/n\).
The resulting sum is the product of the desired moments for the
chosen unit directions times a strictly positive factor, including
all original marked weights. Each summand has the required connected
support, so the sum has nonnegative real part by hypothesis.
Divide by the positive factor \emph{before} taking the limit, since
some marked weights may tend to zero. Continuity of moments gives
all required sign tests on the limiting directions. Rescaling by the
square roots of the limiting frame weights preserves the signs.
Sections~\ref{sec:cycles} and~\ref{sec:fourth} now force every
limiting vector into a single copy, a contradiction.
\end{proof}

\section{Limits of the two arguments}

The rotation \eqref{eq:rotation} satisfies \eqref{eq:row} with
\(\eta=1\). For \(n\ge3\) a negative real part in its expansion
survives pairing that term with its simultaneous conjugate at zero
twist. The result leaves open cancellations among all terms of the
same net phase, the curvature inequality \eqref{eq:current} itself,
and representations using different dual functions at the two ends
of a bond. In particular the sign obstruction gives no counterexample
to the infrared bound.

The one-copy argument controls each mode directly in the cooling
regime \eqref{eq:wave}. It gives no uniform fixed-temperature
estimate as \(L\) grows. A direct proof without reflection positivity
at fixed low temperature for the three-component nearest-neighbor
model, and the full all-temperature question in PC-013622, remain
unresolved here.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}